\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\hypersetup{pdftitle={Distance-eight SI-orderings in graphic and cographic matroids},
pdfauthor={Robert Barritz},pdfsubject={Preprint version 0.8}}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\title{Distance-eight SI-orderings in graphic\\ and cographic matroids}
\author{Robert Barritz\\[3pt]{\small Prepared with substantive AI assistance}}
\date{\small Preprint $\cdot$ Version 0.8 $\cdot$ 23 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Two bases of a graphic or cographic matroid that differ by at most eight
exchanges can be ordered so that replacing any consecutive block of the
source basis by the corresponding target block gives a basis.
The proof uses two exhaustive spanning-tree certificate families on eight
vertices and a directed edge-splitting argument. We show that for every
$k$ the corresponding distance-$k$ guarantee is preserved by minors,
duality, direct sums and two-sums of finite matroids. In a two-sum, two local orders
can be joined at the shared element. Two local pairs of distance eight can
be joined into an SI-ordered pair of distance fifteen when the shared element changes sides. We realize this in a
rank-19 regular matroid that is neither graphic nor cographic and in which
every ordered basis pair admits such an ordering. A second pair, in rank 28,
satisfies the local distance condition although both factors have rank and corank above eight.
\end{abstract}
\noindent\textbf{Assurance status.}
The main results are provisional. Programs checked every case in the
finite spanning-tree calculation, and a proof assistant checked the two
local edge-splitting lemmas. The reductions from those checks to the
distance theorem and the general two-sum argument rely on written proofs.
In its review of revision 0.8.2, Claude Opus 5.5 reviewed the reductions line by line and reconstructed a directed split and the two-sum proof. A fresh session of the same model reconstructed a directed split and an interior two-sum in 0.8.3. Independent verification
covering all essential steps is still needed before the results can be
treated as established. No examination of the proofs by a qualified human
mathematician is recorded.

\section{Introduction and statement}

All matroids are finite. Let $A,B$ be bases of a rank-$r$ matroid $M$. A
\emph{source-$B$ subsequence-interchange ordering}, abbreviated an
\emph{SI-ordering}, is a pair of orders
$A=(a_1,\ldots,a_r)$ and $B=(b_1,\ldots,b_r)$ for which
\begin{equation}\label{eq:si}
 (B\setminus\{b_i,\ldots,b_j\})\cup\{a_i,\ldots,a_j\}
 \quad\text{is a basis for every }1\leq i\leq j\leq r.
\end{equation}
We write each paired position as $(a_i,b_i)$, with the target first and the source second.
The exchanged subsequences here are contiguous intervals. A matroid
is SIBO if each ordered pair of its bases has such an ordering.
The full term is \emph{subsequence-interchangeably base orderable}.
We use Baumgart's spanning-tree terminology~\cite{Baumgart2009}, also
used in the subsequent group-labeled matroid literature~\cite{GMOSY2025}.

The direction in~\eqref{eq:si} matters. Swapping the names of the two
trees does not establish a prescribed terminal statement with the
original source retained. The finite calculation therefore checks each terminal side separately,
keeping $B$ as source in both checks.

\begin{theorem}[Distance eight]\label{thm:main}
Let $M$ be a finite graphic or cographic matroid. If bases $A,B$ satisfy
$d(A,B)=|A\setminus B|\leq8$, then they have a source-$B$ SI-ordering.
\end{theorem}

\begin{corollary}\label{cor:rank}
Every graphic or cographic matroid of rank at most eight, or of corank at
most eight, is SIBO.
\end{corollary}
\begin{proof}
For any bases, $d(A,B)\leq\min\{r(M),|E(M)|-r(M)\}$.
\end{proof}

The obstacle is that a single pair of orders must work for every interval.
For a graphic pair, first contract the edges shared by its bases. The rank
left on their union equals the distance. At distance eight this leaves a
connected spanning-tree problem on at most nine vertices in each component.
Section~2 checks pairs on eight vertices with an edge prescribed at the end
of either order. Sections~3--5 explain why this extra condition pays off:
at a degree-three vertex of a nine-vertex union, smoothing produces an
eight-vertex pair, and placing the smoothed edge last allows the vertex
to be restored without changing the source of exchange. Section~6 lifts
the orders through contraction and passes to cographic pairs by duality.

A second obstacle arises when two pieces share an element that disappears
in a two-sum. A global exchange must keep that element in exactly one
of the two local bases. When it changes sides, merging two local positions
makes both changes happen in the same exchange. This is the mechanism
behind Theorem~\ref{thm:composition} and the distance-fifteen example.

Garamv\"olgyi et al.~\cite[Proposition 4.3]{GMOSY2025} showed that if a
basis pair in rank at most five has no SI-ordering, its bases are disjoint
and the restriction to their union is isomorphic to $R_{10}$. Localizing a pair at distance
$d\leq5$ gives a rank-$d$ minor (Lemma~\ref{lem:localize}).
Graphic and cographic matroids are minor-closed, and $R_{10}$ belongs
to neither class~\cite{Oxley}. Thus the earlier result covers every such
pair through distance five. Theorem~\ref{thm:main} reaches distance eight.

Baumgart introduced the graphic SIBO problem and proved elementary
double-leaf and terminal edge-split extension results
\cite[Theorems 5.6 and 5.7]{Baumgart2009}. We give the two directed
edge-split constructions explicitly, so the reduction can be checked
without inferring a reversal of the source. The new finite ingredient is
the exhaustive prescribed-terminal qualification on eight vertices.
The unrestricted graphic SIBO conjecture remains open.
The two-sum theorem (Theorem~\ref{thm:composition}) extends the distance
bound to matroids assembled from graphic and cographic pieces. For an
individual pair one may instead bound its distances in the pieces, as
Examples~\ref{ex:mixed} and~\ref{ex:large} illustrate. In the latter,
both factors exceed the rank and corank cutoffs for the all-pairs result. Section~\ref{sec:proximity} uses the
interval property to recover a special case of known proximity theorems.

Nearby cyclic-ordering and unique-exchange questions have different
predicates. In particular, Bingmann's computation through twelve vertices
concerns unique-exchange cyclic base orderings~\cite[Section 4.6]{Bingmann2016};
it is not a twelve-vertex qualification of all the interval exchanges
in~\eqref{eq:si}. We retain Baumgart's SI terminology and distinguish these
properties rather than compare their vertex counts as identical results.

\section{The directed finite qualification}\label{sec:finite}

A bispanning pair is a graph whose physical edge set is partitioned into
two spanning trees $A,B$. Distinct parallel physical edges remain distinct
elements. A \emph{simple union} has no loops or parallel edges in
$A\cup B$.

\begin{proposition}[Eight-vertex terminal qualification]\label{prop:terminal}
Let $A,B$ be edge-disjoint spanning trees with a simple union on eight
vertices. For every prescribed edge $d\in A$, there is a source-$B$
SI-ordering with $a_7=d$. Separately, for every prescribed $d\in B$,
there is a source-$B$ SI-ordering with $b_7=d$.
\end{proposition}

This proposition is computer-assisted. We specify its finite universe,
coverage argument and positive witness predicate. Relabel the endpoints
of the prescribed edge to $0,1$. The permutation group preserving the
unordered edge $01$ has order $2\cdot6!=1,440$. There are
$2\cdot8^5=65,536$ labeled spanning trees containing that edge. They
split into 96 edge-rooted tree types.

For each rooted tree $T$, enumerate every seven-edge subset of
$E(K_8)\setminus E(T)$ and retain exactly the spanning trees. Quotient
these by the exact automorphism group of $T$ preserving $01$. The
resulting representatives cover every ordered disjoint pair with the
prescribed edge on the chosen side. Vertex permutations preserving
$\{0,1\}$ preserve the terminal edge, trees and every interval exchange.
A witness therefore transfers to every member of its orbit. The $A$-terminal calculation roots
$A$; the $B$-terminal calculation roots $B$. This changes which tree is
rooted, but every SI test still uses source $B$.

\begin{center}
\begin{tabular}{lrr}
\toprule
Verified quantity & $A$-terminal & $B$-terminal\\
\midrule
Edge-rooted tree types & 96 & 96\\
Pair orbit representatives & 1,245,225 & 1,245,225\\
Fixed-edge labeled pair instances & 1,770,200,880 & 1,770,200,880\\
Checked SI intervals & 34,866,300 & 34,866,300\\
Unresolved representatives & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}

The labeled count weights each pair by
$1,440/|\operatorname{Aut}(A,B,01)|$. It counts fixed-edge labeled
instances, not matroid isomorphism types. The equality of the two counts
does not identify the witness sets or prove one terminal direction from
the other.

Each certificate row records a representative, its orbit weight, and full
orders of both trees. The verifier reconstructs the entire quotient,
requires exactly one row for each expected representative, checks the
specified terminal edge, and tests all $7\cdot8/2=28$ intervals by an
exact tree predicate. Tree generation by Pr\"ufer sequences and quotient
reconstruction do not use the SI discovery search. Orbit weights are
recomputed, not trusted from the stream. Thus the certificates establish
both existence and complete finite coverage.

\section{Padding and elementary reductions}

\begin{lemma}[Leaf padding]\label{lem:padding}
Let $A,B$ be edge-disjoint spanning trees whose union is simple and has
at most eight vertices. For every prescribed edge $d\in A\cup B$,
there is a source-$B$ SI-ordering in which $d$ is last in the order
of the tree containing it.
\end{lemma}
\begin{proof}
The one-vertex case is empty. Any nonempty simple bispanning pair has at
least two original vertices $x\neq y$. Add an artificial vertex $v$ with
an $A$ leaf $vx$ and a $B$ leaf $vy$, keeping all added vertices adjacent
only to these two fixed original vertices. Both trees and simplicity
are preserved. Repeat to eight vertices and prescribe the original edge.

In any resulting SI-ordering, the two artificial leaves at $v$ must be
paired: the singleton exchange removing its $B$ leaf isolates $v$ unless
the unique $A$ edge incident with $v$ is inserted. Delete their paired
position from both orders. A shortened interval either avoids that
position or spans it. In either case its edges are obtained from the
corresponding padded interval tree by deleting the leaf $v$. The result
is a spanning tree on the smaller vertex set. Delete all artificial
vertices this way. Their attachments to fixed original vertices ensure
they remain leaves throughout. The prescribed original edge remains
terminal in its own order.
\end{proof}

\begin{lemma}[Opposite-tree parallel pair]\label{lem:parallel}
Suppose $s\in A$ and $t\in B$ are distinct parallel physical edges.
Identify their endpoints and delete $s,t$ from their respective bases.
Every SI-ordering of the resulting pair lifts by appending $(s,t)$ in
the $A,B$ orders.
\end{lemma}
\begin{proof}
The smaller sets are spanning trees of the contracted graph. An interval
avoiding the appended position lifts its smaller interval tree with $t$;
an interval containing it lifts with $s$. To see either is a tree,
uncontract the common endpoint and add the indicated joining edge. The
lift is connected with the required number of edges, hence is a tree.
\end{proof}

An edge pair common to both bases can instead be contracted as one matroid
element. On restoration, place that common element in the same position
on both sides. Every exchanged set contains it, and contracting it gives
the corresponding smaller interval exchange. We will use this observation
also for general graphic matroids.

\begin{lemma}[Graphic rank at most seven]\label{lem:seven}
Every graphic matroid of rank at most seven is SIBO.
\end{lemma}
\begin{proof}
For a connected representing graph restricted to the two bases, contract
their common edges. Repeatedly reduce opposite-tree parallel pairs by
Lemma~\ref{lem:parallel}. Each tree is itself loopless and has no internal
parallel pair, so the remaining union is simple. Its rank is at most
seven, and it has at most eight vertices. Apply Lemma~\ref{lem:padding}
with any prescribed $B$ edge, then reverse all reductions. Empty pairs
are immediate.

For a disconnected graph, apply this argument in each graph component
and concatenate the paired blocks. An interval meeting several blocks
is a suffix in the first, complete exchanges in the middle, and a prefix
in the last. Each local set is a basis, so the union is a basis.
\end{proof}

\section{The two directed degree-three lifts}\label{sec:lifts}

The following constructions provide the local extension step at arbitrary
rank. They are restatements with explicit source direction of Baumgart's
terminal edge-split mechanism. The attachment vertex $w$ may be an endpoint
of the split edge; opposite-color physical parallel edges cause no problem.

\begin{lemma}[$B$ edge split]\label{lem:b-split}
Let a parent pair have a source-$B$ SI-ordering ending in $(f,d)$, with
$f\in A$ and $d=xy\in B$. Replace $d$ by $xz,zy$ in $B$ and add the
$A$ edge $c=wz$, where $z$ is new and $w$ is old. Then the child has a
source-$B$ SI-ordering.
\end{lemma}
\begin{proof}
The last singleton exchange determines the order of the two halves.
It must connect $w$ through $z$ to the far side of the cut left by $d$.
The two components of $B\setminus d$ contain $x$ and $y$ respectively.
Let $p$ be the half joining $z$ to the component opposite $w$, and $q$
the half joining $z$ to the component containing $w$. Keep every earlier
paired position and replace the final position $(f,d)$ by the following
two positions, each written as (target, source):
\[
                     (f,p),\qquad (c,q).
\]
Let the parent length be $r$. Classify child intervals by their right end.
If it is at most $r-1$, the parent interval tree contains $d$, and the
child tree subdivides $d$ into $p,q$. If it is $r$, the parent interval
ending at $r$ removes $d$ and inserts $f$; the child adds $q$ as a leaf
at $z$. If the interval ends at $r+1$ and includes $r$, it is the parent
interval ending at $r$ with the leaf $c$. Finally, the singleton interval
$[r+1,r+1]$ consists of $B\setminus d$ together with $p,c$. The opposite
choice of $p$ joins its two components through $z$. Every case is a tree.
\end{proof}

\begin{lemma}[$A$ edge split]\label{lem:a-split}
Let a parent pair have a source-$B$ SI-ordering ending in $(d,f)$, with
$d=xy\in A$ and $f\in B$. Replace $d$ by $xz,zy$ in $A$ and add the
$B$ edge $c=wz$. Then the child has a source-$B$ SI-ordering.
\end{lemma}
\begin{proof}
The singleton parent exchange $B\setminus f+d$ is a tree. Thus $x,y$
lie in different components of $B\setminus f$. Let $p$ be the half
joining $z$ to the component opposite $w$, and $q$ the other half. Replace
the last paired position $(d,f)$ by the following two positions,
again written as (target, source):
\[
                     (q,c),\qquad (p,f).
\]
An interval ending before $r$ is its parent interval tree, with the $B$
leaf $c$ added. An interval ending at $r$ is the parent interval ending
at $r-1$, with $q$ added as a leaf. For $[r,r]$ the child set is the unexchanged parent tree $B$ with the leaf $q$ at $z$. An interval ending at $r+1$ and containing $r$ subdivides $d$ in
the parent interval ending at $r$. The last singleton is
$B\setminus f+c+p$, which joins the two components through $z$ by the
choice of $p$. These cases exhaust all intervals and preserve source $B$.
\end{proof}

The two lemmas do not assume that exchanging tree names preserves an
SI-ordering. Their different suffixes and different component cuts are
part of the construction.

\section{Graphic rank eight}

\begin{proposition}\label{prop:nine}
Every simple union of two edge-disjoint spanning trees on at most nine
vertices has a source-$B$ SI-ordering.
\end{proposition}
\begin{proof}
Orders through eight vertices follow from Lemma~\ref{lem:padding}.
For nine vertices the union has $2(n-1)$ edges and average degree
$4-4/n<4$. Each vertex has degree at least two, since each tree has an
incident edge. Therefore a vertex $z$ has degree two or three.

At degree two, $z$ is a leaf in each tree. Delete it and use
Lemma~\ref{lem:seven}; append its two leaves as a pair. Intervals avoiding
that position add the $B$ leaf to a smaller tree, while intervals
containing it add the $A$ leaf.

At degree three, one tree has two incident edges at $z$ and the other
has one. Delete $z$, smooth the two-edge path to a physical edge $d$,
and retain the other endpoint $w$ of the single edge. The smaller
objects are spanning trees on eight vertices. If their union is simple,
Lemma~\ref{lem:padding} makes $d$ terminal on its actual side, preserving
source $B$. Apply Lemma~\ref{lem:b-split} or Lemma~\ref{lem:a-split}.

The only possible new parallelism is between $d$ and an edge of the
opposite tree; it cannot lie within a tree. If it occurs, reduce that
pair. The resulting rank is six. Lemma~\ref{lem:seven} gives an
SI-ordering, and appending the parallel pair makes $d$ terminal on the
required side. The appropriate directed split lemma again restores $z$.
\end{proof}

\begin{theorem}\label{thm:graphic-rank}
Every graphic matroid of rank at most eight is SIBO.
\end{theorem}
\begin{proof}
Use the common-edge and opposite-tree parallel reductions in
Lemma~\ref{lem:seven}. The remaining connected union is simple, of rank
at most eight, hence has at most nine vertices. Apply
Proposition~\ref{prop:nine} and reverse the reductions. Concatenate
component blocks when the representing graph is disconnected.
\end{proof}

\section{Distance localization, duality and composition}

\begin{lemma}[Localization]\label{lem:localize}
For bases $A,B$ of any matroid, let $C=A\cap B$ and
\[
              N=(M/C)|((A\cup B)\setminus C).
\]
Then $N$ has rank $d(A,B)$ and complementary bases
$A_0=A\setminus C$, $B_0=B\setminus C$. An SI-ordering of these bases
extends to one of $A,B$ by pairing all elements of $C$ identically.
\end{lemma}
\begin{proof}
$C$ is independent, and $A_0,B_0$ have cardinality $r(M)-|C|=d(A,B)$
and are bases of $M/C$. Restriction preserves these bases and their
rank. Every smaller interval basis together with $C$ is a basis of $M$.
Insert the identical pairs for $C$ as one block. Intervals entirely
within that block leave $B$ unchanged; every other interval corresponds
to a smaller contiguous exchange with all of $C$ still present.
\end{proof}

\begin{lemma}[Complementary-pair duality]\label{lem:dual}
Suppose $E(N)=A_0\mathbin{\dot\cup}B_0$, both bases of rank $d$.
An SI-ordering in $N^*$ with source $A_0$ and target $B_0$ gives an
SI-ordering in $N$ with source $B_0$ and target $A_0$, using the same
paired positions.
\end{lemma}
\begin{proof}
The complement of
$(A_0\setminus A_I)\cup B_I$ is
$(B_0\setminus B_I)\cup A_I$. A set is a basis of $N^*$ exactly when
its ground-set complement is a basis of $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Localize by Lemma~\ref{lem:localize}. In the graphic case $N$ is graphic
of rank $d\leq8$, so Theorem~\ref{thm:graphic-rank} applies. In the
cographic case $N^*$ is graphic; its rank is $2d-d=d$. Apply the graphic
theorem to the ordered pair with source $A_0$ in $N^*$, then use
Lemma~\ref{lem:dual}. Restore $C$ in either case.
\end{proof}

\subsection{Joining orders across a two-sum}

For $k\ge0$ an integer, write $P_k(M)$ if every ordered pair $(A,B)$ of
bases of $M$ with $d(A,B)\le k$ has a source-$B$ SI-ordering. In a
two-sum $M=M_1\oplus_2 M_2$, the grounds meet only in $p$, which is
neither a loop nor a coloop in either factor. We use the usual basis rule:
a basis is the union of two local bases with $p$ erased, where exactly
one local basis contains $p$. This is the basis rule for the parallel
connection with $p$ deleted~\cite[Proposition 7.1.13(ii)]{Oxley}.
Relabeling elements preserves both distance and the interval predicate. The sizes on the two external
grounds determine which local basis contains $p$. We call the local bases
the \emph{lifts} of the global basis.

\begin{theorem}[Composition]\label{thm:composition}
For each $k\ge0$, the finite matroids with property $P_k$ are closed under
minors, duality, direct sums and two-sums.
\end{theorem}
\begin{proof}
In any source-$B$ SI-ordering a common element $e\in A\cap B$ occupies the
same position on both sides. Otherwise its singleton insertion removes
another element of $B$ and leaves a set of size $r-1$.
For contraction of a nonloop $e$, extend the two minor bases by $e$,
apply $P_k(M)$ at the same distance, and erase that matched position.
Each interval in the shortened order lifts to the interval between its
original endpoints. The resulting basis contains $e$, so contracting
$e$ gives the desired minor basis. For deletion of a noncoloop the two
bases and their interval bases already avoid the deleted element. Deletion
of a coloop agrees with contraction, and contraction of a loop agrees
with deletion. This proves minor closure.

For duality, take bases $A',B'$ of $M^*$ at distance $d\leq k$.
By Lemma~\ref{lem:localize} it suffices to order the complementary pair
$A_0,B_0$ in its localized minor $N$ of rank $d$. Its dual $N^*$ is a
minor of $M$ by duality of deletion and contraction, so it has $P_k$ by
minor closure. Since $A_0$ and $B_0$ are complementary bases of $N$,
they are also bases of $N^*$ at distance $d$. In $N^*$ take $A_0$ as source and $B_0$ as target.
Lemma~\ref{lem:dual} complements every interval basis to give the
required order in $N$ with source $B_0$. Restore the common elements.

For a direct sum, the two local distances add to the global distance.
Concatenate the local paired orders. Each global interval meets each
factor in an interval or the empty set, and the local mixed bases combine.

For a two-sum, let $(A_i,B_i)$ be the lifts of $(A,B)$ in factor $i$,
and put $d_i=|A_i\setminus B_i|$. If the lifts of $A$ and $B$ both
assign $p$ to factor 1, use the local pairs in $M_1/p$ and
$M_2\setminus p$. Their distances add to $d(A,B)$, and minor closure
supplies the local orders. Concatenate them, restoring $p$ on side 1 in
every local mixed basis. The two-sum basis rule applies. The other
same-side assignment follows by interchanging the factors.

The remaining case cannot be handled by simply concatenating the local
orders. An interval might then make only one of the two changes at $p$,
leaving both local bases, or neither, with $p$.

It remains to join the orders when $p$ changes sides. Number the factors
so that $p\in A_1\cap B_2$ and $p\notin B_1\cup A_2$. Counting external
elements gives
\begin{equation}\label{eq:distance}
 d(A,B)=d_1+d_2-1.
\end{equation}
Since $p\in A_1\setminus B_1$ and $p\in B_2\setminus A_2$, both local distances are positive, so each is at most $d(A,B)$.
Choose local SI-orderings. With target elements written first, factor 1
has the paired position $(p,f)$ and factor 2 has $(g,p)$. Denote the
lists before and after these positions by $L_i,R_i$. Use the global list
\[
       L_1,\ L_2,\ (g,f),\ R_1,\ R_2 .
\]
Every external element occurs once in its respective order. To recover
the order of either factor, erase the other factor's positions and
restore its original pair at $(g,f)$. Thus each global interval projects
to a local interval, possibly empty. An interval missing $(g,f)$ leaves
$p$ in the source basis on side 2. An interval containing $(g,f)$
removes $p$ on side 2 and inserts it on side 1. Exactly one of the local
mixed bases therefore contains $p$ in either case. Removing $p$ from
their union gives precisely the required global interval basis.
The projection argument also permits an arbitrary order-preserving shuffle
of the two prefixes and, independently, of the two suffixes.
\end{proof}

For a small instance, take two uniform matroids of rank two, so any
two distinct elements of a factor form a basis. Use local paired lists
$[(a,b),(p,f)]$ and $[(g,p),(c,d)]$, with the seven labels distinct.
Their ground sets are the labels in the respective lists. The merged
list is $[(a,b),(g,f),(c,d)]$, with source $\{b,f,d\}$.
Exchanging the first two positions gives $\{a,g,d\}$. Its local bases
are $\{a,p\}$ and $\{g,d\}$, so $p$ has moved to the first factor.
Exchanging just the last position gives $\{b,f,c\}$, whose local bases
are $\{b,f\}$ and $\{p,c\}$. Here $p$ stays in the second factor.
In both cases the local bases determine the global basis after $p$ is erased.

B\'erczi, M\'atrav\"olgyi and Schwarcz~\cite[Lemma 3.4 and Figure 2]{BMS}
already synchronized steps at the shared element in basis-pair
reconfiguration. When both local exchange sequences use that element,
their bound on the global length is the sum of the local lengths minus
one. For SI-orderings one must additionally show that every contiguous
block of the merged order projects to valid local exchanges. The
argument above supplies this interval condition. We make no claim of
priority for the general two-sum closure statement.

For disjoint basis pairs in opposite channels of a representable two-sum
(the shared element changes sides), the project note of 21 September
2026 (MTP-C079) merges the two positions containing $p$
and characterizes the compatible shuffles by projecting global orders
back to the factors~\cite{September}. The forward argument above uses
only the basis rule and thus applies to arbitrary finite matroids.
An earlier graphic composition of Baumgart uses a bispanning subgraph
and its contraction~\cite[Theorem 5.8]{Baumgart2009}. There the local
bases combine directly. In a two-sum the merged position synchronizes
the change of side at $p$. Chen also splits bases by the side containing
$p$. Chen's two-sum proof derives bounds on isolating sums from tensor
identities over an infinite field. No SI-order is merged in that proof
\cite[Theorem 5.1 in v1 and Theorem A.1 in v2]{Chen}.

\begin{corollary}[Mixed sums]\label{cor:closure}
A finite matroid has $P_k$ exactly when each of the 3-connected pieces
in the canonical tree decomposition of each connected component has
$P_k$~\cite[Theorem 8.3.10]{Oxley}. The remaining circuit and cocircuit
pieces are always SIBO. The same equivalence holds for SIBO.
Every iterated direct sum or two-sum of graphic and cographic matroids
has $P_8$. If each starting matroid has rank or corank at most eight,
the resulting matroid is SIBO.
\end{corollary}
\begin{proof}
Split into connected components. The decomposition theorem for a connected
matroid builds it by two-sums from 3-connected pieces, circuits and
cocircuits~\cite[Theorem 8.3.10]{Oxley}. Each summand is a minor up to
relabeling~\cite[Proposition 7.1.21]{Oxley}, so minor closure gives necessity.
Circuit and cocircuit matroids have corank one or rank one, respectively.
Any two of their bases differ in at most one element: match the common
elements and pair the single difference. Singleton components are equally
immediate. Thus all these pieces are SIBO. Closure under sums gives
sufficiency, and applying it for every $k$ gives the SIBO equivalence.

For graphic and cographic starting pieces apply Theorems~\ref{thm:main}
and~\ref{thm:composition} at $k=8$.
When each starting piece has rank or corank at most eight, Corollary~\ref{cor:rank} gives $P_k$ in
every starting matroid for every $k$. Theorem~\ref{thm:composition}
then gives $P_k$ for each $k$ in the sum. In particular, graphic pieces
represented by connected graphs on at most nine vertices have rank at
most eight. If all 3-connected pieces of a graphic matroid have such
representations, the matroid and its dual are SIBO.
\end{proof}

\begin{corollary}[Local distances and distance fifteen]\label{cor:fifteen}
Let $M$ be given with a decomposition into graphic and cographic matroids
by direct sums and two-sums, and let $(A,B)$ be an ordered pair of its bases. If each induced pair at a leaf
has distance at most eight, the global pair has an SI-ordering. In
particular, at a single two-sum of graphic or cographic factors where
$p$ changes sides, local distances $(8,8)$ give global distance $15$
and an SI-ordering.
\end{corollary}
\begin{proof}
Lift the pair recursively through the given decomposition. Starting with
the leaf orders from Theorem~\ref{thm:main}, join them at each node.
At a same-side two-sum erase the matched common $p$ from its local
order, using the contraction argument above. At an opposite-side two-sum
the merged-position proof works whenever the two local orders exist.
Equation~\eqref{eq:distance} gives $8+8-1=15$. A global distance of fifteen alone does not imply that both local
distances are at most eight: the same count allows, for example, local
distances twelve and four. The uniform conclusion for mixed sums is
$P_8$; $P_{15}$ does not follow from this argument.
\end{proof}

\begin{example}[A mixed matroid and a pair at distance fifteen]\label{ex:mixed}
Let $G=K_9$, $H=K_{4,5}$, and form $M=M(G)\oplus_2 M^*(H)$ along an
edge of each. The graphic factor has 36 elements and rank 8. The
cographic factor has 20 elements, rank $20-8=12$ and corank 8. Thus $M$
has 54 elements, rank $8+12-1=19$ and corank 35. Corollary~\ref{cor:closure}
gives an SI-ordering for every pair of its bases.

This sum is regular by closure of regular matroids under two-sums.
Each factor survives as a minor up to renaming $p$: in the other factor
restrict to a circuit through $p$, then contract all but $p$ and one
other element of that circuit. The resulting parallel pair replaces
$p$ by its mate. The graphic and cographic classes are minor-closed.
By Whitney's planar duality criterion~\cite[Theorem 5.2.2]{Oxley}, nonplanarity of $G$ excludes a cographic
representation of $M$ and nonplanarity of $H$ excludes a graphic one.

Here is a pair realizing the distance in Corollary~\ref{cor:fifteen}.
On vertices $0,\ldots,8$ of $G$, let $A_1$ and $B_1$ be the paths
with vertex orders $(0,1,\ldots,8)$ and $(0,2,4,6,8,1,3,5,7)$.
They are disjoint spanning trees. Take $p=01$ in $A_1$.
In $H$ write the parts as $u_0,\ldots,u_3$ and $v_0,\ldots,v_4$
and identify $u_0v_0$ with $p$. On the first four vertices of each
part let $D_j=\{u_i v_{(i+j)\bmod 4}:0\le i<4\}$. Each of
$D_0\cup D_1$ and $D_2\cup D_3$ is an eight-cycle. Define
\[
 T_0=((D_0\cup D_1)\setminus\{u_0v_1\})\cup\{u_0v_4\},\qquad
 T_1=((D_2\cup D_3)\setminus\{u_0v_3\})\cup\{u_1v_4\}.
\]
Deleting one
edge makes a spanning path on the first eight vertices, and the added
edge attaches $v_4$ as a leaf. The trees are disjoint, and only $T_0$
contains $p$. In $M^*(H)$ take $A_2=E(H)\setminus T_0$ and
$B_2=E(H)\setminus T_1$. Now $p\in B_2$, both local distances are
eight, and the induced global pair has distance fifteen. The support
places the four common elements $E(H)\setminus(T_0\cup T_1)$ in the final
four matched positions and checks all $19\cdot20/2=190$
nonempty intervals in the rank-19 basis.
\end{example}

\begin{example}[Distance fifteen beyond the bounded-piece criterion]\label{ex:large}
Enlarge the factors of Example~\ref{ex:mixed} to form
$M(K_{10})\oplus_2 M^*(K_{5,6})$, keeping the same basepoint.
The two factors have (rank, corank) equal to $(9,36)$ and $(20,10)$.
Consequently the rank-or-corank hypothesis of Corollary~\ref{cor:closure}
fails on both pieces. The sum has $45+30-2=73$ elements and rank $28$.

In the graphic factor add the edge $09$ to both old paths as a leaf.
In the bipartite graph add $u_4v_0$ and $u_0v_5$ to both old trees
$T_0,T_1$. Each new vertex is attached by one edge, so both enlarged
sets are spanning trees. Take their complements in the full thirty-edge
ground set for the cographic bases. Their common tree edges cancel when
computing distance, and taking complements preserves distance. Both
local distances therefore remain eight and $p$ still switches sides.
Corollary~\ref{cor:fifteen} gives an SI-order for this particular pair
at distance fifteen. This conclusion uses only the two chosen pairs.

One can check the order explicitly. Append $09$ and the eight new
bipartite edges outside the two common tree leaves to the old global
order, each matched to itself. In every exchanged set the graphic tree
gains one leaf and the complement tree gains the two specified leaves.
The supplement checks all $28\cdot29/2=406$ global intervals.
\end{example}

\section{Application to forbidden basis sums}\label{sec:proximity}

Let $\Gamma$ be an abelian group and $\psi:E(M)\to\Gamma$ a labeling,
with $\psi(X)=\sum_{e\in X}\psi(e)$. A basis $X$ is $F$-avoiding if
$\psi(X)\notin F$, for a finite $F\subseteq\Gamma$. The following
special case explains how consecutive exchanges yield a nearby avoiding
basis.

\begin{corollary}[An interval-exchange proof of a known proximity bound]\label{cor:seven}
Let $M$ be a finite graphic or cographic matroid, with elements labeled
in any abelian group. If $|F|\leq7$ and an $F$-avoiding basis exists,
then every basis $A$ has an $F$-avoiding basis $X$ such that
$|A\setminus X|\leq|F|$.
\end{corollary}
\begin{proof}
The assertion is immediate for $F=\varnothing$. Otherwise put $k=|F|$
and suppose a counterexample exists. The reduced-counterexample lemma
of Garamv\"olgyi et al.~\cite[Lemma 2.3]{GMOSY2025} supplies a minor
$N$ of rank $r=k+1\leq8$, complementary bases $A_0,B_0$, a labeling
$\psi_0:E(N)\to\Gamma$ into the same group, and a forbidden set $F_0$
of size $k$ for which $B_0$ is uniquely avoiding. Both matroid classes
are minor closed. Theorem~\ref{thm:main} therefore gives a source-$B_0$
SI-ordering of $A_0,B_0$.

Its $r$ nonempty prefix-exchange bases
\[
 P_j=(B_0\setminus\{b_1,\ldots,b_j\})\cup\{a_1,\ldots,a_j\},
 \qquad 1\leq j\leq r,
\]
all differ from $B_0$, because the two bases are disjoint. Thus all their
sums lie in $F_0$. There are $k+1$ prefixes but only $k$ forbidden sums. Two prefixes, say $P_i,P_j$ with $i<j$, therefore have the same sum.
The nonempty interval exchange $I_{i+1,j}$ is a basis different from
$B_0$ by SI, but
\[
 \psi_0(I_{i+1,j})
   =\psi_0(B_0)+\psi_0(P_j)-\psi_0(P_i)=\psi_0(B_0).
\]
This is a second avoiding basis, a contradiction. This is the published
prefix-collision mechanism~\cite[Lemma 2.4]{GMOSY2025}; it uses no division
or restriction on the abelian group.
\end{proof}

Chen's 22 September 2026 preprint already gives the bound $|F|$ for
representable matroids and arbitrary finite $F$ as a special case of
a product bound for multiple labelings~\cite{Chen}. Graphic and
cographic matroids are representable, so that result includes
Corollary~\ref{cor:seven} and predates version 0.7 (10 October), which contained that corollary. Bhardwaj
gave another proof for representable matroids~\cite{Bhardwaj}.
Liu, Oki and Xu subsequently proved weighted proximity for finite
matroids: every minimum-cost basis lies within $|F|$ exchanges of a
minimum-cost $F$-avoiding basis when one exists~\cite[Theorem 1]{Liu}.
Taking all costs zero gives the unweighted statement. These results
locate an avoiding basis, whereas \eqref{eq:si} prescribes exchanges
for every contiguous block of one fixed pair of orders. Chen's
two-sum theorem concerns a hereditary isolation property used for
proximity~\cite[Theorem 5.1 in v1 and Theorem A.1 in v2]{Chen}.

\section{Verification, provenance and scope}\label{sec:verification}

Each of the two finite qualifications has 96 rooted-tree types and
1,245,225 pair orbits. Assertion-enabled Python checkers reconstruct
the quotient, recompute orbit weights and validate 28 intervals per
witness with exact graph tests. The complete replays cover 2,490,450
witnesses and 69,732,600 intervals. A separately written traversal
sampled one witness from each nonempty stream and verified 5,320 intervals
across 190 witnesses. The general reductions in Sections 3--6 are
mathematical arguments. Lean~4.19 checked the two directed local split
lemmas in Section~4 for edge-disjoint spanning trees in finite multigraphs. Its scope
ends at those two lemmas. The general composition theorem has a written
proof. The supplement checks the 190 intervals in Example~\ref{ex:mixed}
and the 406 in Example~\ref{ex:large} against the two-sum basis rule.
It also checks eighteen orders per example with the merge in position
five and nonempty prefixes and suffixes from both factors.
Whether all graphic basis pairs admit SI-orderings remains open. The
regular matroid $R_{10}$ already has a bad rank-five pair~\cite{GMOSY2025}.

Robert Barritz directed the work and takes responsibility for the paper.
ChatGPT audited the September note~\cite{September}, evaluated version 0.7,
and supplied the basis-rule argument for Theorem~\ref{thm:composition} and the rank-19 example.
Codex wrote the proof text, checked the argument and prepared the revisions, the explicit mixed-example witnesses and the supplementary checks.
Codex developed the October Lean formalization of Lemmas~4.1--4.2. The retained records do not identify the individual authors of the version 0.7 eight-vertex search, certificates and certificate checkers.
In reviewing 0.8, Claude checked that proof and example, replayed the certificates,
identified the earlier two-sum construction~\cite{BMS}, and suggested the duality and
decomposition results and the larger example. During the 0.8.2 review, Claude Opus 5.5 saw project-memory titles and summaries without opening the files. The same model audited 0.8.3 and 0.8.5--0.8.10 in separate, fresh, memory-free sessions. The model belongs to the same family as the Claude contributor to 0.8.

The author's own published \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R) governs verification and disclosure.
For this revision the author also applies the guide to organization and
readability~\cite{Readability}. The supplement records the 0.8.2 review in \nolinkurl{Review-0.8.2-response.txt}
and the 0.8.3 and 0.8.5 audits in \nolinkurl{Audit-0.8.3-response.txt}
and \nolinkurl{Audit-0.8.5-response.txt}. The audit findings for 0.8.6 and 0.8.7 are recorded in \nolinkurl{Audit-0.8.6-response.txt} and \nolinkurl{Audit-0.8.7-response.txt}. The 0.8.8 and 0.8.9 audit findings are in
\nolinkurl{Audit-0.8.8-response.txt} and \nolinkurl{Audit-0.8.9-response.txt}. See \nolinkurl{Audit-0.8.10-response.txt} for the audit of 0.8.10.
Codex checked the present corrections.
The predecessor~\cite{Previous} recorded candidate status under
v2.4.2~\cite{AIMR242}. The results remain provisional (candidate status)
under the October v2.6 edition~\cite{AIMR26}. The finite calculation, local formal proofs
and written structural results have the distinct scopes given above.
The archive \nolinkurl{MP04-v0.8-support.zip} contains the source,
certificates and claim-by-claim evidence in \texttt{Verification-report.txt}.
Original contributed material is offered under CC0~1.0. Third-party
sources retain their own terms. Corrections may be sent through
the author's form at \url{https://tally.so/r/XxVr7O}.

\end{document}